\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D47}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={Strict nonnegative rank and the extension complexity of binary matroids},pdfauthor={William Bergamo},
 pdfsubject={Astra Papers 021. Research preprint. Lean proofs of the main results. No peer review.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\rk}{\operatorname{rank}}

\allowdisplaybreaks[1]
\fancypagestyle{opening}{\fancyhead{}}
\newcommand{\pos}{\operatorname{rk}_{++}}
\newcommand{\nn}{\operatorname{rk}_{+}}
\newcommand{\sep}{\operatorname{sep}_{+}}
\newcommand{\xc}{\operatorname{xc}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\PP}{\mathcal P}
\newcommand{\cB}{\mathcal B}
\newcommand{\cG}{\mathcal G}
\newcommand{\dd}{\mathbin{\triangle}}
\begin{document}
\thispagestyle{opening}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 021 \quad / \quad PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink}Strict nonnegative rank and the\\[1mm] extension complexity of binary matroids\par}
  \vspace{4mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 29 December 2026 \quad / \quad Version 1\par}
\end{center}
\begin{abstract}
We construct simple binary matroids on $N$ elements whose base polytopes
require $2^{\Omega((\log N)^2/\log\log N)}$ inequalities in any linear
extended formulation. The same bound holds for monotone separation of
the Boolean function that tests whether a set spans. The underlying matrix
counts basis elements outside a binary hyperplane. Its real and nonnegative ranks
are both $N$, yet even one everywhere positive summand in a nonnegative
rank-one decomposition forces superpolynomially many terms. This answers
questions of Aprile and Hrube\v{s}. The main difficulty is that the
positive summand can be arbitrarily small. We rescale it to one, find
common weights for all remaining factors, and use ordinary rank to account
exactly for the pieces on which a local parity test fails. A second
application gives explicit tautological DNFs with superpolynomial
nonnegative tensor rank after every admissible positive shift.
\end{abstract}

\section{One counting matrix, three questions}

Take the seven nonzero binary triples, the points of the Fano plane.
Fix $y=110$ and mark a point $u$ if $u\cdot y=1$ over $\F_2$.
The basis $\{100,010,001\}$ has two marked points. The basis
$\{110,001,100\}$ has one. Every basis has at least one, since the
unmarked points lie in a proper subspace. Put these counts in a table
with one row for each basis and one column for each nonzero $y$.
Each point contributes a rectangle of ones, on the rows containing it
and the columns marking it. Seven
nonnegative rank-one terms therefore suffice.

Can we keep a short decomposition if we insist on setting aside a
positive contribution at \emph{every} entry? Setting aside one gives
the slack of the inequality saying that a basis uses at least one marked
point. Setting aside $10^{-100}$ preserves all the positive entries and
can make the new table look almost identical to the old one. We will
construct larger binary configurations for which \emph{every} positive
amount, however small, makes the remaining table hard to decompose.

For a real nonnegative matrix $A$, write $\nn(A)$ for the minimum number
of outer products of nonnegative vectors summing to $A$. For positive $A$,
$\pos(A)$ requires all entries of the factors to be positive. Let $J$
denote the all-ones matrix of the indicated shape. Write $\xc(P)$ for
the least number of inequalities in a polyhedron with affine image $P$.
Equalities are free. For a monotone Boolean function $f$ on $N$ bits,
$\sep(f)$ is the least number of inequalities in a polyhedron with affine
image $Q\subseteq\R^N$ such that
\[
 f(s)=1\quad\Longleftrightarrow\quad
 \exists u\in Q\quad u\le s,\qquad s\in\{0,1\}^N.
\]
The final coordinatewise comparison is free. We allow unrestricted real
coefficients and any finite number of variables. All logarithms have base two.

\paragraph{The family.}
For an integer $k\ge128$ let
\[
 q=2^k,\qquad n=q^2,\qquad b=1024kq,\qquad m=nb.
\]
Group $m$ coordinates into $n$ blocks of $b$ bits. Let $G$ consist of
\emph{all} nonzero vectors in $\F_2^m$ supported on at most 17 blocks.
Write $N=|G|$. These distinct columns represent a simple binary matroid
of rank $m$ since all coordinate units occur. Let $\cB$ be the set
of its bases and let $H_y=\{u\in G:u\cdot y=0\}$ for $0\ne y\in\F_2^m$.
Define
\[
 A_{R,y}=|R\setminus H_y|\quad(R\in\cB),\qquad
 f(s)=[\,s\text{ contains a basis}\,],\qquad
 P=\operatorname{conv}\{\one_R:R\in\cB\}.
\]
We identify a set with its incidence vector. Every $H_y$ spans $y^\perp$.
Indeed, choosing a coordinate $i$ with $y_i=1$, the vectors
$e_j+y_j e_i$ for $j\ne i$ belong to $G$ and form a basis there.

\begin{theorem}\label{thm:main}
Put $T_0=2^{kq^2/2}$. The family above satisfies
$2^{kq}\le N\le 2^{20000kq}$ and the following bounds.
\begin{enumerate}
\item $A$ has positive integer entries and $\rk A=\nn(A)=N$. If
$A=uv^\top+\sum_{j=1}^r a_j b_j^\top$ with $u,v$ strictly positive and
$a_j,b_j$ nonnegative, then $r>T_0$. Consequently $\pos(A)>T_0$ and
$\nn(A-\epsilon J)>T_0$ for every $\epsilon>0$ for which the matrix
is nonnegative.
\item $\sep(f)+3N>T_0$ and $\xc(P)+3N>T_0$.
In fact, the same inequality bound holds for every LP whose image
$Q$ contains $P$ and satisfies $\sum_{u\notin H_y}z_u>0$ for every
$z\in Q$ and every nonzero $y$.
\end{enumerate}
In particular, writing $w=\lfloor\log N\rfloor$, the strict rank and both
LP complexities exceed
\[
 2^{\left\lfloor w^2/(1600000000\lfloor\log w\rfloor)\right\rfloor}.
\]
\end{theorem}

Hrube\v{s} \cite[Section 6, Problems 3 and 4]{hrubes} asks for an
explicit monotone function with superpolynomial separation complexity
and an explicit positive matrix whose strict rank is superpolynomial in
its nonnegative rank. Aprile \cite[p.~2]{aprile} asks whether binary
matroids have polynomial extension complexity or admit a
superpolynomial lower bound. The theorem gives the lower-bound answer.
The three conclusions share one obstruction. Earlier work established a
nonconstructive gap for strict rank \cite{hrubes} and stronger numerical
lower bounds for explicit nonbinary matroids \cite{pp}. Here the matrix
is explicit and the matroids are representable over $\F_2$. In particular, the
separation result already implies the base-polytope result. The latter
also transfers to the independence polytope by taking its face of
maximum cardinality.

\paragraph{What is explicit?}
No choice of a good random object enters the definition of $G$. Its size is
$\sum_{j=1}^{17}\binom nj(2^b-1)^j$. Enumerate the supports and their
nonzero block values in lexicographic order. This takes polynomial time
in $N$, including writing out the $m$-bit columns. Gaussian elimination
tests spanning and validates a list of basis elements. An entry of $A$
is computable from this list and $y$ by $m$ dot products. The probabilistic
argument below selects a hard submatrix \emph{inside} this table.

For a Boolean family at every length $s$ use the largest $N\le s$ in the
sequence, ignoring extra bits, and use zero below the first length.
The formula for $N$ is strictly increasing and can be evaluated with
counts capped at $s+1$. The displayed bounds imply that consecutive
logarithms have bounded ratio. Fixing the extra bits to zero in a
separator costs at most $s-N$ inequalities for those coordinates, by
imposing the corresponding dominance constraints before projection.
This preserves the asymptotic lower bound.

\paragraph{Route through the proof.}
Section~\ref{sec:lp} explains why an LP forces a positive term.
Section~\ref{sec:test} gives a general test for ruling out such a term.
Its proof occupies Sections~\ref{sec:rank}--\ref{sec:assembly}.
The test uses binary parities to measure a matrix in two ways. A short
sum of local violations is cheap in a certain rank measure. A positive
term, once scaled to one, has large correlation with a sum of parity
characters. Other terms could cancel this correlation. We cut them into
rectangles on which the average sign can be controlled, charging all
incompatible pieces by rank before summing. The same weights must work
for all factors or the rank estimate for the original sum would be lost.
Section~\ref{sec:binary} embeds the test into $A$. Section~\ref{sec:cube}
gives an alternative construction on a cube and the tensor application.

\section{How a linear program gives a positive term}\label{sec:lp}

Here is the reduction, with the dominance comparison kept explicit.
For Boolean vectors $U_x,V_y$ of length $N$ put
$D_{xy}=\sum_i U_{xi}(1-V_{yi})$. Each coordinate contributes one
nonnegative product. This is the directed disagreement matrix of the
two lists.

\begin{lemma}\label{lem:lp}
Suppose every $U_x$ dominates a point in an affine image of a polyhedron
with $s$ inequalities, and no $V_y$ does. Then $D$ is a strictly positive
rank-one term plus at most $s+3N$ nonnegative products.
\end{lemma}
\begin{proof}
Write the constraints as $Az\le b$, $Bz=h$, with projection $c+Pz$.
Pick a feasible $z_x$ with $c+Pz_x\le U_x$. For column $y$ the additional
constraints $Pz\le V_y-c$ make the system infeasible. By the finite
Farkas alternative there are multipliers $\lambda,\mu\ge0$ and unrestricted
$\nu$, depending on $y$, with
\[
 \lambda^\top A+\nu^\top B+\mu^\top P=0,\qquad
 \eta_y=-\lambda^\top b-\nu^\top h-\mu^\top(V_y-c)>0.
\]
For completeness, write equalities as pairs of inequalities and eliminate
one variable at a time. Keep all zero-coefficient rows and combine each
lower bound with each upper bound to remove the variable using nonnegative
multipliers. This is exact since all the lower bounds must be below all
the upper bounds, and a missing side imposes no restriction. At the end
a negative constant upper bound on zero witnesses infeasibility.
Tracing its multipliers back gives the displayed certificate.

Rescale each certificate so that $\mu_i\le1$. Then
\[
 \mu^\top(U_x-V_y)
 =\eta_y+\lambda^\top(b-Az_x)+\mu^\top(U_x-c-Pz_x).
\]
The right side contributes a positive term independent of $x$ and $s+N$
nonnegative products. For $u=U_{xi}$, $v=V_{yi}$, add the two products
\[
 u(1-v)-\mu_i(u-v)=(1-\mu_i)u(1-v)+\mu_i v(1-u).
\]
Summing proves the claim. In particular the proof never needs $U_x$
itself in the image.
\end{proof}

For the binary configuration take $U_R=\one_R$ and $V_y=\one_{H_y}$.
A basis spans, and $H_y$ cannot span. This gives $D=A$ and also proves
the ordinary factorization and positivity in Theorem~\ref{thm:main}.
Moreover a Boolean point dominates a point of $P$ exactly when it
contains a basis. Indeed, each coordinate absent from the Boolean point
must be absent from every basis with positive coefficient in a dominated
convex combination. Thus Lemma~\ref{lem:lp} applies to either LP in that
theorem. For the last assertion of part 2, the image contains each
basis indicator. A point below $\one_{H_y}$ would have nonpositive sum
outside $H_y$, contradicting the hypothesis. Thus the same proof works
even when the only requirements are acceptance of the bases and rejection
of the indicated hyperplanes. There is no prescribed positive lower
bound on those sums.

\section{A parity test for positive terms}\label{sec:test}

We first allow general dimensions. Let $E$ be a set of $n$ positions,
$I$ a set of $m$ checks, $L=2^b$, and $X=(\F_2^b)^E$ of size $D=L^n$.
Both $x$ and $y$ range over $X$. Choose $S_i\subseteq E$ and an affine
binary function $\tau_i(y)$ for each $i\in I$. Define
\[
 z_i=\tau_i(y)+\sum_{e\in S_i} x_e\cdot y_e \pmod 2,\qquad
 C_T=(-1)^{\sum_{i\in T}z_i},\qquad M=\sum_{i\in I}\frac{1-C_{\{i\}}}{2}.
\]
Thus $M$ counts failed checks. Put $\partial T=\mathop{\triangle}_{i\in T}S_i$,
the positions used oddly often. The signs multiply by symmetric difference,
$C_T C_W=C_{T\dd W}$. For a cutoff $t$, write
\[
 \PP=\{T\subseteq I:|T|\le t\},\qquad c=|\PP|,\qquad
 K=\sum_{T\in\PP} C_T .
\]
In particular $c\le(1+m)^t$ by listing the members of a set with blank
padding. The constant term in $K$ will give correlation on compatible
rectangles.

\paragraph{Hypotheses.}
Take integers $\ell\ge2$ and $d\ge1$ with $2d\le t$. We use
\begin{align}
 L=\ell^{128},\quad 128d\le n,\quad 2^n\le\ell^{2d},\quad
 m,c\le\ell^2,\quad 2(1+nb)^{4d}\le\ell^{16}.\label{eq:size}
\end{align}
For every $T$ of size at most $t+d$ assume
\begin{equation}\label{eq:exp}
 |\partial T|\le2d\ \Longrightarrow\ |T|\le d,
 \qquad |T|+d>t\ \Longrightarrow\ |\partial T|\ge128d.
\end{equation}
The first condition limits what can be learned by fixing a few blocks.
The second controls the effect of crossing the cutoff.

\begin{theorem}\label{thm:test}
Under \eqref{eq:size}--\eqref{eq:exp}, let $U,V\subseteq X$ satisfy
\begin{equation}\label{eq:guard}
 2^n|U|\ge D,\qquad \sum_{x\in U,\,y\in V}K(x,y)\ge |U|(D-c).
\end{equation}
If $M$ on $U\times V$ is a positive outer product plus $r$ nonnegative
outer products, then $r>\ell^{8d}$.
\end{theorem}

A useful case of \eqref{eq:guard} occurs when each row in $U$ makes
each nonempty character in $\PP$ balanced on the full column set. Then
the row sum is $D$ and one may even delete a column. This is how we
exclude $y=0$ in the binary example.

\section{A rank estimate with exact cancellation}\label{sec:rank}

Let $\odot$ denote entrywise multiplication. Use the Walsh matrix
$R(x,y)=(-1)^{\sum_e x_e\cdot y_e}$, and define
\[
 Y=R\odot K,\qquad \mu(F)=\rk(Y\odot F),\qquad
 \sigma(F)=\sum_{x,y}K(x,y)F(x,y).
\]
Rank here and below is over $\R$. We extend restrictions by zero. The
quantity $\mu$ is subadditive and cannot increase under separate row and
column scalings, including restrictions. Two estimates make this choice
of $Y$ useful.

\begin{lemma}\label{lem:trace}
For every real table $F$,
$\sigma(F)^2\le\mu(F)D^3c^2\|F\|_\infty^2$, with the maximum entry norm.
\end{lemma}
\begin{proof}
Write $Z=Y\odot F$. The score $\sigma(F)$ equals the Frobenius inner
product of $R$ and $Z$. Since $RR^\top=D\,\mathrm{Id}$ by character
orthogonality, projecting the columns of $R$ onto the column space of
$Z$ gives squared Frobenius norm $D\,\rk Z$. This projection preserves
the inner product. Cauchy--Schwarz and
$\|Z\|_F^2\le D^2c^2\|F\|_\infty^2$ finish the proof.
\end{proof}

\begin{lemma}\label{lem:toggle}
Set $B_0=L^{n-128d}=D/\ell^{16384d}$. For $|W|\le d$,
$\mu(J-C_W)\le2cB_0$. Consequently $\mu(M)\le2mcB_0$.
\end{lemma}
\begin{proof}
In $R\odot C_T$, the dot products on $\partial T$ cancel. Row dependence
is confined to the other $n-|\partial T|$ blocks, so rank is at most
$L^{n-|\partial T|}$. In the expansion
\[
 Y\odot(J-C_W)=\sum_{T\in\PP} R\odot C_T-
                   \sum_{T\in\PP}R\odot C_{T\dd W},
\]
every index common to both sums disappears. A remaining index has size at
most $t+d$ and greater than $t-d$ because toggling $W$ crosses the cutoff.
By \eqref{eq:exp} its boundary has size at least $128d$. There are at most
$2c$ remaining terms. Apply this to singletons and sum.
\end{proof}

The signs in $K$ prevent us from directly lower-bounding $\sigma$ on an
arbitrary nonnegative product. The next two sections explain how to
retain a large score while paying little rank.

\section{Common weights for arbitrary factors}\label{sec:cells}

Use the parameters
\[
 H=D/\ell^{16d},\qquad p=\ell^{96},\qquad \delta=\ell^{16}.
\]
A \emph{cell} is a set $A\subseteq X$ with a specified assignment on at
most $d$ positions, called its pins. Pin lists are ordered by position. All points in $A$ agree with
the pins. We require three further properties.
\begin{enumerate}
\item $|A|\ge H/(2p^d)$.
\item On any $s$ unpinned positions, each assignment has probability at
most $2/p^s$ under the uniform law on $A$.
\item Any system of at most $4d$ affine binary equations on the $nb$ bits
that holds somewhere in $A$ holds on at least $|A|/\delta$ points there.
\end{enumerate}
The second condition gives cancellation for a fresh dot product. The
third lets us condition on a few equations without losing that cancellation.

\begin{lemma}\label{lem:extract}
Every subset of $X$ of size at least $H$ contains a cell.
\end{lemma}
\begin{proof}
With $x$ uniform in the subset, choose positions $S$ and values $z$
maximizing $p^{|S|}\Pr[x_S=z]$. This is at least one by the empty choice.
There are at most $D/L^{|S|}$ points with that assignment, so the score
is at most $\ell^{16d-32|S|}$. In particular $|S|\le d$. The selected
part has size $h\ge H/p^d$. Maximality, applied to any extension by $s$
positions, gives the second condition there with numerator one.

As long as a system as in the third condition cuts out a nonempty part
of the current set of size less than $h/\delta$, remove that part. The
threshold uses the initial $h$ throughout. Each system has an indicator
over $\F_2$ of degree at most $4d$, obtained by multiplying its affine
satisfaction bits. Take one point removed at each step. Each earlier
indicator vanishes on all later points and takes value one at its own
point. This triangular evaluation matrix proves linear independence.
The monomials of degree at most $4d$ are spanned by products of $4d$
choices from the bits and the constant one. Hence there are at most
$(1+nb)^{4d}\le\delta/2$ removals. At least half the points remain,
which costs at most a factor two in the second condition. At termination
the third condition holds as well.
\end{proof}

\begin{lemma}\label{lem:weights}
For any nonnegative functions $a_1,\dots,a_r$ on $X$ there is one
$w:X\to[0,1]$ with $\sum_x(1-w(x))\le rH$ such that each $w a_j$ is
a nonnegative linear combination of cell indicators.
\end{lemma}
\begin{proof}
Consider the compact convex set of tuples $(w a_j)_j$ for all weights
with the stated bounds. Compare it with the compact convex set of tuples
$\big(\sum_A z_{jA}\one_A\big)_j$, where the sum runs over all cells
and $0\le z_{jA}\le 2\sum_x a_j(x)$. If disjoint, strict separation gives
functions $u_j$ for which the pairing with \emph{every} tuple of the
first set is smaller than with \emph{every} tuple of the second.

Put $h_j=\sum_A\min(0,\sum_{x\in A}u_j(x))\le0$. Fewer than $H$ points
have $u_j(x)<h_j$, for otherwise Lemma~\ref{lem:extract} gives a
nonempty cell in that set, with sum strictly below $h_j$, impossible by
the definition of $h_j$. Let $w$ be one off the union of these exceptional
sets and zero on it. This is feasible. Its pairing is at least
$\sum_j h_j\sum_x a_j(x)$. Yet by taking $z_{jA}$ at its upper endpoint
exactly for negative cell sums and zero elsewhere, the second set attains
$2\sum_j h_j\sum_x a_j(x)$, which is no larger. This contradicts strict
separation.
\end{proof}

Neither the number of cells used nor any ratio between values of $a_j$
enters the bound. Applying the lemma on the two sides gives one row scaling
and one column scaling of a whole decomposition.

\section{Which parts of a rectangle can cancel?}\label{sec:local}

Consider two cells $A,B$ with union of pin positions $F$, so $|F|\le2d$.
The characters that use only pinned positions in their bilinear part form
the set
\[
 \cG_F=\{T\in\PP:\partial T\subseteq F\}.
\]
Every such $T$ has size at most $d$ by \eqref{eq:exp}. The symmetric
difference of two members has size at most $2d\le t$ and boundary inside
$F$, so this is a group. Its union $I_F$ has size at most $2d$. Indeed
each coordinate occurring in the group occurs in exactly half its members,
by translation by any member containing it. The average size is therefore
$|I_F|/2\le d$.

Define the table
\[
 B_F=J-\frac{1}{|\cG_F|}\sum_{T\in\cG_F} C_T .
\]
At a given point the signs form a character of this group. If one sign
is negative, translation by its index makes the sum zero. Otherwise the
average is one. Thus $B_F$ is the indicator that at least one of these
local tests fails, and Lemma~\ref{lem:toggle} gives
\begin{equation}\label{eq:localrank}
 \mu(B_F)\le 2c^2 B_0 .
\end{equation}
The key feature is that $B_F$ depends on the pin \emph{positions} alone
as a choice of table. This permits grouping many different cells before
charging rank.

\begin{lemma}\label{lem:cellscore}
Put $\alpha=D^2/\ell^{384d}$. The retained table
$Q=\one_{A\times B}\odot(J-B_F)$ satisfies
$\sigma(Q)\ge\alpha\|Q\|_\infty$.
\end{lemma}
\begin{proof}
Split the rectangle according to the bits
\[
 (x_e\cdot y_e)_{e\in F},\qquad (\tau_i(y))_{i\in I_F}.
\]
Each dot product has at least one input fixed, so these are affine
conditions on just one side each. If both are fixed its value is
constant. There are at most $4d$ bits. Each nonempty part is a rectangle
$A'\times B'$ with each side at least $H/(2p^d\delta)$ by the cell
conditions. All signs for $\cG_F$ are fixed on it. Retain the part
precisely when they are all positive.

For $T\in\PP\setminus\cG_F$, put $s=|\partial T\setminus F|\ge1$.
On a retained part $C_T$ is a Walsh sign on these $s$ blocks times a
column sign and a constant sign. The row and column marginals on those
blocks have point masses at most $2\delta/p^s$ by conditioning. Absorb
the column sign by summing signed masses at each value. The absolute
signed mass at each value is still bounded by the unsigned mass.
Each of the two vectors therefore has squared Euclidean norm at most
$2\delta/p^s$. The Walsh matrix on $s$ blocks has operator norm $L^{s/2}$.
Consequently
\[
 \left|\E_{A'\times B'} C_T\right|
 \le 2\delta(L^{1/2}/p)^s
 \le 2\ell^{-16}\le \frac1{2c}.
\]
There is at least the empty index in $\cG_F$. Hence the mean of $K$
is at least $1/2$ on the retained part. Its score is at least
\[
 \frac12\left(\frac{H}{2p^d\delta}\right)^2
 =\frac{D^2}{8\ell^{224d+32}}\ge\alpha .
\]
The retained parts are disjoint. If there are none then $Q=0$.
\end{proof}

\section{Combining score and rank}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:test}]
Suppose $r\le\ell^{8d}$. Divide the rows and columns on $U\times V$ by
the two strictly positive factors and extend by zero. The resulting
matrix has $\mu$ at most $2mcB_0$ and equals
$\one_{U\times V}+\sum_j a_j b_j^\top$ for nonnegative factors.
Apply Lemma~\ref{lem:weights} to all $a_j$ and separately to all $b_j$,
obtaining $w,v$. After these two scalings the first term is
$W(x,y)=\one_{U\times V}(x,y)w(x)v(y)$. By \eqref{eq:guard},
$|K|\le c$, and $1-wv\le(1-w)+(1-v)$,
\[
 \sigma(W)\ge |U|(D-c)-2cDrH\ge |U|D/2\ge\alpha.
\]
Indeed $c\le D/4$ and $2crH/|U|\le 2\ell^{2-6d}\le1/4$.
In particular $W$ is nonzero and $\sigma(W)\ge\alpha\|W\|_\infty$.

Expand each of the other products using its two nonnegative cell
representations. In every cell pair discard the part indicated by $B_F$.
Let $P_*$ be the sum of $W$ and all retained contributions. By
Lemma~\ref{lem:cellscore}, linearity and the triangle inequality,
\[
 \sigma(P_*)\ge\alpha\|P_*\|_\infty,\qquad P_*\ge W\ge0.
\]
To bound the cost of the discards, group each factor by its pin list.
There are at most $g=2^n L^d\le\ell^{130d}$ such lists, including values.
For a fixed $j$ and pair of lists the entire discarded contribution is
$B_F$ multiplied entrywise by \emph{one} outer product. Its row factor
is the sum of the weighted cell indicators with the first list, and
its column factor is the corresponding sum for the second list.
This identity also holds for overlapping cells. Equation~\eqref{eq:localrank}
now gives
\[
 \mu(P_*)\le 2mcB_0+r g^2\,2c^2B_0 .
\]
There is no factor counting individual cells. Using $m,c\le\ell^2$ and
$B_0=D/\ell^{16384d}$, the right side is at most $D/\ell^{8192d}$.
For example its numerator after division by $B_0$ is bounded by
$4\ell^{268d+4}$. It follows that
\[
 \mu(P_*)D^3c^2\le D^4\ell^{4-8192d}<\alpha^2 .
\]
Lemma~\ref{lem:trace} forces $P_*=0$, a contradiction.
\end{proof}

The proof also controls the supports of the terms in a short sum even
without an everywhere positive term.

\begin{proposition}\label{prop:support}
Assume \eqref{eq:size}--\eqref{eq:exp}. Suppose
$Z=\sum_{j=1}^r a_j b_j^\top$ with nonnegative factors,
$r\le\ell^{8d}$ and $\mu(Z)\le D/\ell^{8192d}$. Then the indicator
of the support of each summand has $\mu$ at most $D/\ell^{4d}$.
After removing at most $rH$ rows and $rH$ columns, common to all
summands, the bound improves to $D/\ell^{8192d}$.
\end{proposition}
\begin{proof}
Apply the same weighting and discarding without a reserved term. The
retained sum has score at least $\alpha$ times its maximum norm and
masked rank at most $D/\ell^{8192d}+rg^2\,2c^2B_0\le2D/\ell^{8192d}$.
The same strict trace inequality holds even with this factor two, so the
retained sum is zero. All its terms are nonnegative. Each weighted
summand thus equals its discarded part, with masked rank at most
$g^2\,2c^2 B_0\le D/\ell^{8192d}$. Dividing out the nonzero row and
column factors converts the product to its support indicator.
The zero sets of the common weights have size at most $rH$ each.
Restoring those rows and columns adds at most $2rH$ to rank, and
$\ell^{-8192d}+2\ell^{-8d}\le\ell^{-4d}$.
\end{proof}

\section{Embedding the test in a binary matroid}\label{sec:binary}

Return to $q,n,b,m$ in the introduction. Set
\[
 t=q,\qquad d=q/128,\qquad \ell=2^{8kq},\qquad L=2^b .
\]
Then \eqref{eq:size} holds. In detail, $128d=q\le n$,
$2d\log\ell=kq^2/8\ge n$, and $\log(1+m)\le8k$ since
$m=1024kq^3$ and $k\ge128$. Thus $\log c\le8kq$ and
$1+4d\log(1+nb)\le1+32kd\le16\log\ell$.

\begin{lemma}\label{lem:sparse}
There are $m$ sets $S_i\subseteq[n]$, each of size at most 16,
such that $|\partial T|\ge2|T|$ whenever $|T|\le2q$.
\end{lemma}
\begin{proof}
For each $i$ independently draw 16 positions uniformly with replacement
and keep the positions of odd multiplicity. Fix a set of $s$ indices,
$1\le s\le 2q$. If fewer than $2s$ positions occur oddly in all $16s$
draws, at most $9s$ positions occur at all. Indeed each occupied position
of even multiplicity costs at least two draws. Thus at least $7s$ draws
repeat an earlier value. For any specified $7s$ draw times, the probability
of repetition at every one is at most $(16s/n)^{7s}$ by successive
conditioning. There are at most $2^{16s}$ choices of times and $m^s$ choices of indices. A union bound gives
a failure probability at most
\[
 \sum_{s=1}^{2q}\left[m\,2^{16}(32q/n)^7\right]^s<1,
\]
because the bracket is $2^{61}k/q^4<1/2$. This proves existence.
\end{proof}

Since $t+d\le2q$, small boundary implies $|T|\le d$, and
$|T|>t-d$ gives $|\partial T|\ge128d$. This proves \eqref{eq:exp}.
Identify the checks with the individual coordinates. Use $\tau_i(y)=y_i$,
so the check vector at $x,y$ is $B(x)y$ for the square binary matrix
defined by
\[
 (B(x)y)_i=y_i+\sum_{e\in S_i} x_e\cdot y_e .
\]
Here $y_i$ denotes a bit and $y_e$ in a dot product denotes a block.
Let $U$ be the set of $x$ for which $B(x)$ is invertible.

\begin{lemma}\label{lem:invert}
$|U|\ge D/2^n$. For $V=X\setminus\{0\}$ the score condition in
\eqref{eq:guard} holds.
\end{lemma}
\begin{proof}
Start with the identity and insert the blocks one at a time. If the
current map $B$ is invertible, adding block $e$ changes it to
$y\mapsto By+a(x_e\cdot y_e)$, where $a_i=[e\in S_i]$. If $a=0$
there is no change. Otherwise a nonzero kernel vector would have to
be $y=B^{-1}a$ and would require $x_e\cdot y_e=1$. At least half the
choices of $x_e$ avoid this, even if $y_e=0$. Induction proves the count.

For such an $x$, $B(x)y$ ranges over every binary word exactly once
as $y$ varies. Every nonempty character sums to zero, so $K$ has row
sum $D$. At $y=0$ its value is $c$. Removing this column gives $D-c$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every row of $B(x)$ uses at most the 16 selected blocks and the block
containing its unit coordinate. For $x\in U$ these rows are distinct,
nonzero and form a basis $R_x$ in $G$. On $U\times V$ we have
\[
 M(x,y)=|\{i:(B(x)y)_i=1\}|=A_{R_x,y}.
\]
Rows may be repeated in this pullback, which simply repeats the
corresponding row factors. Theorem~\ref{thm:test} gives
$r>\ell^{8d}=2^{kq^2/2}$. Reserve any one term of a strictly positive
factorization, or reserve $\epsilon J$ when factoring a shifted table.
The LP conclusions follow by Lemma~\ref{lem:lp}. We prove the
matching ordinary-rank lower bound just below. The minimum entry of
$A$ is one, as seen on the coordinate basis and a unit column. Thus
the admissible positive shifts are precisely $0<\epsilon\le1$.

For the length bounds, restricting to any 17 blocks gives at least
$2^{17b}-1$ elements. Listing up to 17 block positions with values,
using zero values for padding, gives at most $(n2^b)^{17}$.
These imply the claimed bounds on $N$. Put $a=\lfloor kq^2/4\rfloor$.
Both $\log N$ and $\lfloor w^2/(1600000000\lfloor\log w\rfloor)\rfloor$
are at most $a$, using $\log N\le20000kq\le a$, $\lfloor\log w\rfloor\ge k$
and $q\ge80000$. Hence the last displayed power in the theorem plus
$3N$ is at most $4\cdot2^a\le T_0$.
\end{proof}

\paragraph{Indexing and nonvacuity.}
For dense addresses use every $m^2$-bit row string as an ordered matrix.
Send invalid matrices to the coordinate basis and the zero column address
to the first unit vector. Testing support and invertibility takes polynomial
time in the address length. This duplicates rows and columns, preserving
the factorization bounds in both directions. No unranking of unordered
bases is needed. To see that strict factorizations exist,
write $p=|\cB|$, $c_0=pN+1$ and $s_y=\sum_R A_{R,y}$. Then
\[
 A=(\mathrm{Id}+J/c_0)
    \left(A-\one s^\top/(c_0+p)\right).
\]
Both factors are strictly positive because $1\le A_{R,y}\le N$ and
$s_y\le pN<c_0+p$. The simplex on $\cB$ gives a finite LP.

\paragraph{The exact ordinary rank.}
Write $A=RC$ with $R$ the basis incidence matrix and $C_{u,y}=[u\cdot y=1]$.
The matrix
$D_{y,v}=-2(-1)^{y\cdot v}/2^m$ is a right inverse of $C$. Indeed
$2C_{u,y}=1-(-1)^{u\cdot y}$, so after inserting the zero column in
the sum, $(CD)_{u,v}$ is the difference of the mean Walsh characters
for $u+v$ and $v$. This is $[u=v]$ since $v\ne0$. To see that $R$
has full column rank, suppose $Rz=0$. Replace a coordinate unit $e_i$
in the coordinate basis by any $u\in G$ with $u_i=1$. This gives a
basis, hence $z_u=z_{e_i}$ by subtracting the two row equations.
Taking $u=e_i+e_j$ links every pair of units. Thus all entries of $z$
agree, and their sum on the coordinate basis is zero, so $z=0$.
Consequently $\rk A=\nn(A)=N$.

\section{A parity contradiction and a tensor application}\label{sec:cube}

Here the checks have a fixed inconsistent sum. Use independent labels
on both directions of each edge of the $k$-dimensional cube. Each
directed edge is used by both its endpoints. Write
\[
 m=2^k,\quad n=km,\quad b=km,\quad L=2^b,\quad
 N_c=mL^{2k},\quad T_c=2^{km^2/16384},\qquad k\ge64 .
\]
The checks are vertices, the blocks are directed edges, $S_i$ consists
of all $2k$ incident directed edges, and $\tau_i=[i=0]$.
Each edge contributes twice to the sum of checks and the charge
contributes once. Their sum in $\F_2$ is always one, so $M$ is positive.

\begin{theorem}\label{thm:cube}
For this table $\nn(M)\le N_c$. In a decomposition with one positive
term, the number of further nonnegative products exceeds $T_c$.
Thus every admissible positive shift has nonnegative rank greater than
$T_c$, and $\pos(M)>T_c$. There is also a monotone inconsistency test
on $N_c$ input bits with separation complexity greater than $T_c-3N_c$.
\end{theorem}
\begin{proof}
At a vertex, partition the rows by the incident labels. For each of
the $L^{2k}$ choices, violation depends only on the column. Summing
over vertices proves the upper bound.

For $T$ a vertex set, write $T+z$ for a binary translation. By following
the coordinates of $z$ one by one and applying the triangle inequality
for symmetric difference,
\[
 2|T|(1-|T|/m)=\E_z|T\dd(T+z)|
 \le\tfrac12\sum_{j=1}^k|T\dd(T+e_j)|=\tfrac12|\partial T|.
\]
The last equality counts both directions of each crossing edge. Hence
$|\partial T|\ge2|T|$ through size $m/2$. Take
$t=m/4$, $d=m/1024$, $\ell=2^{b/128}$. This gives \eqref{eq:exp}.
For \eqref{eq:size}, $c\le2^m\le\ell^2$, $n\le2d\log\ell$ since
$m\ge65536$, and $\log(1+nb)\le4k$ gives the trace bound
$1+4d\log(1+nb)\le16\log\ell$. The other conditions are immediate.

Use rows whose first bit in every block is one and all columns. These
rows have fraction $2^{-n}$. Every nonempty $T\in\PP$ has nonempty
boundary, so in each chosen row $C_T$ is balanced by varying a bit
of $y$ on that boundary. Theorem~\ref{thm:test} yields
$\ell^{8d}=T_c$ as claimed.

Index the Boolean inputs by vertices $i$ and lists of incident labels
$\gamma=(\gamma_e)_{e\in S_i}$. An active bit requests
$\sum_{e\in S_i}\gamma_e\cdot y_e=\tau_i$. Accept exactly inconsistent
lists, a monotone property decidable by binary elimination. For row $x$
activate its list at every vertex, an inconsistent system by parity.
For column $y$ activate every request it satisfies. Directed disagreement
is exactly $M(x,y)$. Lemma~\ref{lem:lp} proves the last assertion.
\end{proof}

Since $\log N_c=k+2k^2m\le3k^2m$, the threshold dominates every fixed
power of $N_c$. The exponent is of order
$(\log N_c)^2/(\log\log N_c)^3$.

\paragraph{A tautology.}
A DNF is a disjunction of terms, each a conjunction of literals.
Let $\chi(A)$ record the number of terms satisfied at each assignment,
as a tensor with one binary index per variable. A nonnegative rank-one
tensor is a product of nonnegative one-variable functions, optionally
times a nonnegative constant. In the polynomial encoding, a specified bit contributes its literal
and an unspecified bit contributes the sum of its two literals.
Expanding a product thus contributes one to exactly the coefficients
indexed by assignments satisfying that term. The following addresses the all-shift
tensor question of Part \cite[Section 5, Question 1]{part}.

\begin{corollary}\label{cor:dnf}
There are explicit tautological DNFs $A_k$ on $K_k\le3N_c^2$ variables
with at most $2K_k$ terms for which
$\chi(A_k)-\epsilon\one$ requires more than $T_c$ nonnegative rank-one
tensors for every admissible $\epsilon>0$. This is superpolynomial in
$K_k$.
\end{corollary}
\begin{proof}
For each vertex list every joint assignment to its $2k$ incident
$x$-blocks and $2k$ incident $y$-blocks violating its check. Write
one conjunction fixing exactly those bits for each such assignment.
At any full assignment there is one satisfied term per failed check.
Let $P$ be the number of terms. We have
$L^{2k}\le P\le mL^{4k}$, where the lower bound follows by setting
all incident $x$-blocks at the charged vertex to zero and varying all
its incident $y$-blocks.

For each term $C$ introduce a distinct fresh bit $z_C$ and replace $C$
by $C\land z_C$ and $C\land\neg z_C$. Exactly one copy is satisfied
when $C$ holds. Thus the count is unchanged for every setting of the
fresh bits, and is always positive. There are $K_k=2nb+P\le3N_c^2$
variables and $2P\le2K_k$ terms. Listing all $mL^{4k}\le mP^2$ candidates
and testing each parity takes polynomial time in $K_k$.

Fix the fresh bits to zero and flatten the remaining tensor across $x$
versus $y$. Each nonnegative rank-one term gives a nonnegative outer
product. The resulting matrix is exactly $M-\epsilon J$, so
Theorem~\ref{thm:cube} gives the bound simultaneously for all shifts.
\end{proof}

Under Part's coefficient encoding this yields the corresponding
depth-three $\Sigma\Pi\Sigma$ algebraic monotone calculus lower bound
by \cite[Corollary 2.9]{part}. We use that correspondence externally.
The flattening argument concerns unrestricted nonnegative tensor rank.
It gives no general lower bound for greater arithmetic depth.

\section{Relation to previous work}

\paragraph{Strict rank and monotone separation.}
Hrube\v{s} \cite[Sections 3.3--3.4]{hrubes} relates positive
factorizations, shifts and monotone separation, and proves a
nonconstructive exponential separation in Proposition 3.15. The
advance in Theorem~\ref{thm:main} is an explicit family for the two
questions in his Section 6. The positive product is allowed to vary
by row and column. The conclusion holds at each size simultaneously
for all positive shifts, including amounts smaller than any prescribed
function of the length. The LP model is also related to weak monotone
LP gates studied by de Oliveira Oliveira and Pudl\'ak \cite{lp}.
We make no claim for general circuits of LP gates.

Fleming, G\"o\"os, Grosser and Robere \cite[Theorem 9]{conical}
separate a unit-shift measure from ordinary monotone separation.
Their result shows why a lower bound at shift one alone would leave
the separation question open. Our use of a truncated sum of characters
and real rank draws on rank lifting for span programs
\cite{lifting}. The use of dense rectangles is related to nonnegative
lifting \cite{conical}. Here the weighting in Lemma~\ref{lem:weights}
and the exact rank charge in \eqref{eq:localrank} work together.
An additive error on a small exceptional set could swamp the positive
term before scaling, or multiply arbitrarily large factors after scaling.

\paragraph{Matroids.}
Rothvo\ss{} \cite{roth} obtained exponential lower bounds for general
matroids by counting. Pelleriti and Pokutta \cite[Main Theorem 6
and Appendix D]{pp} give explicit matroids with much larger lower bounds,
including for semidefinite and approximate formulations. Their
Proposition D.11 gives a $U_{2,4}$ minor, excluding binary
representability. Our examples are simple and binary. The lower bound
is superpolynomial in the number of elements and concerns linear
formulations. It does not give an exponential bound in that number or
a semidefinite lower bound. Conversely, polynomial upper bounds for
regular matroids \cite{af,regular} are consistent with our result.
On any three coordinates the seven nonzero vectors give a Fano
restriction, excluding regularity.

\paragraph{Tautologies.}
Part \cite[Sections 3--5]{part} proves bounds for several classes of
nonnegative representations, including depth-three bounds with a lower
cutoff on the shift. A cutoff that decays exponentially with size still
leaves smaller shifts available to a proof. Corollary~\ref{cor:dnf}
uses a different family, with inner products and a separate fresh bit
per term. It removes the cutoff for that family. The tensor result is a
consequence of the same matrix obstruction.

\section{Verification and contributions}

The accompanying \href{https://github.com/bugduino/astra-papers/tree/main/papers/021-binary-matroids/lean}{Lean 4 development}
proves the finite statements of Theorem~\ref{thm:main} for the displayed
family, including both rank equalities, existence of a finite strict
factorization, the real LP model with free equations, the outer
relaxation bound, the actual convex hull of basis indicators and
the integer-logarithm bound.
It uses invertibility over $\F_2$ as the basis criterion. The sparse
existence argument, common weights, parity estimates, support bound,
cube construction and shifted tensor lower bound are included.
The code treats factorization lower bounds by quantifying over
every finite family of factors. It imposes no precision bound.
The proof guide lists the declarations by statement.

The indexing algorithms and their running times, interpolation between
family lengths, conventional identifications with matroid terminology,
the independence-polytope face observation, and the interpretation
through Part's proof system are written arguments. The repository also
includes small exact checks for illustration. Formal checking of a
statement does not certify its historical novelty.

This is a research preprint and has not been peer reviewed.
William Bergamo set the research direction, designed and refined the
prompts, redirected the investigations and requested independent
challenges, literature checks and formal verification. OpenAI Astra
developed the proofs, wrote most of the manuscript and produced the
code under his direction. The additional automated checks were AI
reviews.

\end{document}